\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Exponential decay in two-dimensional vector spin glasses with at least four components},pdfauthor={Yan Ru Pei},pdfkeywords={classical O(n) model, vector spin glass, exponential decay, mass gap, two dimensions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Sph}{S^{n-1}}
\newcommand{\dinf}{\operatorname{dist}_\infty}
\newcommand{\ninf}[1]{\|#1\|_\infty}
\newcommand{\op}{\mathrm{op}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Exponential decay in two-dimensional vector spin glasses\\ with at least four components}
\author{Yan Ru Pei\\[0.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24101644}{doi:10.5281/zenodo.24101644}}

\begin{document}
\maketitle

\begin{abstract}
We consider the classical $O(n)$ model on subgraphs of $\Z^2$ with nearest-neighbour couplings of
arbitrary sign and magnitude at most $\beta$, a class that contains the vector spin glasses. Assuming
one estimate from a recent unrefereed manuscript on the $O(4)$ model, a decay bound in a square with
pinned boundary whose proof uses no positivity of the couplings, we show the following for every
$n\ge4$ and every $\beta$. The two-point function of the free measure decays exponentially, uniformly
in the graph and in the couplings; the one-point function decays exponentially in the distance to any
set of pinned spins, uniformly in the pinned values; and the same bounds hold in every infinite-volume
Gibbs state. The decay rate is at least
$c(\beta)\exp\bigl(-\pi\beta-C_0\sqrt{(1+\beta)\log(2+\beta)}\bigr)$, uniformly in $n$, where
$c(\beta)>0$ is the constant of the cited estimate and $C_0$ is absolute. We state exactly what we use
from that manuscript. Two conditioning steps reduce every case to the estimate. Conditioning on the
spins on the boundary of a box around a site turns free, pinned and infinite-volume measures into a
pinned square with arbitrary boundary values. For $n\ge5$, conditioning on $n-4$ coordinates of every
spin leaves an $O(4)$ model whose couplings have the same bound on their magnitude and no external
field.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The model and the question}

Fix an integer $n\ge2$ and write $\omega_n$ for the uniform probability measure on the unit sphere
$\Sph\subset\R^n$. We use the maximum norm $\ninf{\cdot}$ on $\Z^2$ and the distance $\dinf$ it
induces, with the convention $\dinf(x,\emptyset):=\infty$.

\begin{definition}\label{def:pinned}
A \emph{finite pinned system} is a tuple $(V,E,P,b,\xi)$ in which $V\subset\Z^2$ is finite, $E$ is a
set of nearest-neighbour edges of $\Z^2$ with both endpoints in $V$, $P\subset V$ is the set of pinned
sites, $b\in\R^E$ is the array of couplings, and $\xi\in(\Sph)^P$ gives the pinned values. Its measure
is the probability measure on $(\Sph)^{V\setminus P}$ with density proportional to
\begin{equation}\label{eq:model}
\exp\Bigl(\sum_{\{x,y\}\in E}b_{xy}\,\sigma_x\cdot\sigma_y\Bigr)
\end{equation}
with respect to $\prod_{x\in V\setminus P}\omega_n(d\sigma_x)$, where $\sigma_p:=\xi_p$ for $p\in P$.
We write $\langle\cdot\rangle$ for its expectation. When $P=\emptyset$ we call it the \emph{free
measure} of $(V,E,b)$.
\end{definition}

No sign condition is placed on $b$. When the couplings are positive this is the ferromagnetic $O(n)$
model, and when they are sampled at random with both signs it is a vector spin glass; our statements
are deterministic and hold for every array $b$ with $|b_e|\le\beta$.

For positive couplings, Polyakov~\cite{Polyakov} predicted that correlations decay exponentially at
every temperature when $n\ge3$. A proof has recently been posted~\cite{OAI215}, and Ding, Huang and
Yang~\cite{DHY} have given an independent proof by a different method. The first concerns the free measure on finite subgraphs with couplings in $[0,\beta]$. The second
treats the homogeneous model on boxes with free or constant boundary spins, and site-weighted
couplings; its authors remark that decay under arbitrary boundary conditions is expected but does not
follow immediately from their argument~\mbox{\cite[Remark~1.3]{DHY}}. For couplings of arbitrary sign, van Enter and
Fr\"ohlich~\cite{vanEnterFroehlich} proved the absence of symmetry breaking for $N$-vector spin glass
models in two dimensions. We ask for a rate: do correlations decay exponentially at every temperature
when the couplings have arbitrary signs, and when part of the system is pinned?

\subsection{Results}

For $\beta>0$ put
\begin{equation}\label{eq:Xi}
\Xi(\beta):=\exp\Bigl(\pi\beta+C_0\sqrt{(1+\beta)\log(2+\beta)}\Bigr),
\end{equation}
where $C_0$ is an absolute constant, fixed in Remark~\ref{rem:reading}\,(iv). All our results use
one input, Proposition~\ref{prop:input} below, which is taken from the manuscript~\cite{OAIO4}; its
standing is discussed in Section~\ref{sec:input}. It states that in an $O(4)$ model on a square whose
boundary spins are all pinned, to arbitrary values, with couplings in $[-\beta,\beta]$ of either sign,
the expectation of a spin at distance $r$ from the boundary has norm at most $A(\beta)e^{-m(\beta)r}$,
with constants $A(\beta)\ge1$ and
\begin{equation}\label{eq:rate}
m(\beta)=\frac{c(\beta)}{s(\beta)},\qquad 1\le s(\beta)\le\Xi(\beta),\qquad c(\beta)>0.
\end{equation}
These are constants of the $O(4)$ model; the theorems below hold with the same $A(\beta)$ and
$m(\beta)$ for every $n\ge4$.

\begin{theorem}[One-point decay under arbitrary pinning]\label{thm:one}
Assume Proposition~\ref{prop:input}. Let $n\ge4$ and $\beta>0$. For every finite pinned system
$(V,E,P,b,\xi)$ with $b\in[-\beta,\beta]^E$ and every $x\in V\setminus P$,
\begin{equation}\label{eq:one}
\bigl|\langle\sigma_x\rangle\bigr|\ \le\ A(\beta)\,\exp\bigl(-m(\beta)\,\dinf(x,P)\bigr).
\end{equation}
If $P=\emptyset$ then $\langle\sigma_x\rangle=0$. The bound is uniform in $n\ge4$, in $V$, $E$ and
$P$, in the pinned values $\xi$ and in the couplings $b\in[-\beta,\beta]^E$.
\end{theorem}

\begin{theorem}[Two-point decay]\label{thm:two}
Assume Proposition~\ref{prop:input}. Let $n\ge4$ and $\beta>0$. For every finite pinned system
$(V,E,P,b,\xi)$ with $b\in[-\beta,\beta]^E$ and all $x,y\in V\setminus P$,
\begin{equation}\label{eq:two}
\bigl\|\langle\sigma_x\sigma_y^{T}\rangle\bigr\|_{\op}\ \le\ A(\beta)\,
\exp\Bigl(-m(\beta)\,\min\bigl\{\ninf{x-y},\ \max\{\dinf(x,P),\dinf(y,P)\}\bigr\}\Bigr).
\end{equation}
The bound \eqref{eq:two} is uniform in $n\ge4$. For the free measure,
$\langle\sigma_x\sigma_y^{T}\rangle=n^{-1}\langle\sigma_x\cdot\sigma_y\rangle I$, and therefore
\begin{equation}\label{eq:free}
\bigl|\langle\sigma_x\cdot\sigma_y\rangle\bigr|\ \le\ n\,A(\beta)\,e^{-m(\beta)\ninf{x-y}}.
\end{equation}
\end{theorem}

Here $\sigma_x\sigma_y^T$ is the $n\times n$ matrix with entries $\sigma_x^i\sigma_y^j$, and
$\|\cdot\|_{\op}$ is the operator norm. In a pinned system the two-point function need not decay in
$\ninf{x-y}$ alone when both sites are close to pinned spins: it is not truncated, and it contains
$\langle\sigma_x\rangle\langle\sigma_y\rangle^T$, which need not be small there.

\begin{theorem}[Infinite volume]\label{thm:gibbs}
Assume Proposition~\ref{prop:input}. Let $n\ge4$, $\beta>0$, and let $b$ be any array of couplings on
the nearest-neighbour edges of $\Z^2$ with $|b_e|\le\beta$ for every edge. Every Gibbs measure $\mu$ of
the corresponding specification on $(\Sph)^{\Z^2}$, in the sense of the DLR equations~\cite{FriedliVelenik},
satisfies, for all $x,y\in\Z^2$,
\begin{equation}\label{eq:gibbs}
\mu(\sigma_x)=0\qquad\text{and}\qquad
\bigl\|\mu(\sigma_x\sigma_y^{T})\bigr\|_{\op}\le A(\beta)\,e^{-m(\beta)\ninf{x-y}}.
\end{equation}
\end{theorem}

Couplings equal to zero are allowed, so Theorem~\ref{thm:gibbs} covers every infinite subgraph of
$\Z^2$. It does not assert that the Gibbs measure is unique.

\begin{corollary}[Vector spin glasses]\label{cor:sg}
Assume Proposition~\ref{prop:input}. Let $n\ge4$, $\beta>0$, and let the couplings $(b_e)$ be random
variables with $|b_e|\le\beta$ almost surely, with any joint law. Then for almost every realization
and every finite subgraph $(V,E)$ of $\Z^2$, the free measure satisfies
\begin{equation}\label{eq:chi}
\frac1{|V|}\sum_{x,y\in V}\langle\sigma_x\cdot\sigma_y\rangle^2\ \le\
n^2A(\beta)^2\sum_{z\in\Z^2}e^{-2m(\beta)\ninf{z}}\ <\ \infty,
\end{equation}
so the spin-glass susceptibility $\chi_{\mathrm{SG}}:=|V|^{-1}\sum_{x,y\in V}\langle\sigma_x\cdot\sigma_y\rangle^2$
is bounded uniformly in the volume and in the realization. If $\sigma$ and $\tau$ are two independent
samples of the free measure and $q:=|V|^{-1}\sum_{x\in V}\sigma_x\cdot\tau_x$ is their overlap, then
\begin{equation}\label{eq:overlap}
\langle q^2\rangle\ \le\ \frac{n\,A(\beta)^2}{|V|}\sum_{z\in\Z^2}e^{-2m(\beta)\ninf z}.
\end{equation}
\end{corollary}

\begin{remark}[The rate]\label{rem:rate}
By \eqref{eq:rate} the correlation length $1/m(\beta)$ is at most $\Xi(\beta)/c(\beta)$, uniformly in
$n\ge4$. The class of couplings contains the ferromagnet $b\equiv\beta$. For the ferromagnetic $O(4)$
model, the manuscript~\cite{OAIO4} states in its Theorem~1.1 that the transfer gap of the periodic
limit, which is the inverse correlation length there, is bounded above and below by multiples of
$\sqrt\beta\,e^{-\pi\beta}$ for large $\beta$. The factor $\Xi(\beta)$ in our bound has the same
leading exponent $\pi\beta$, and so does the bound itself provided $\log(1/c(\beta))=o(\beta)$. We do
not know whether $c(\beta)$ can be taken independent of $\beta$; see
Remark~\ref{rem:reading}\,(iv).
\end{remark}

\subsection{The input and the idea of the proof}\label{sec:idea}

The manuscript~\cite{OAIO4} studies the ferromagnetic $O(4)$ model. Sections~3.1--3.10 of it, on
preliminary mixing, are written for a larger class: a square whose boundary spins are fixed, with
couplings of arbitrary sign and a fixed rotation, called a twist, inserted in each bond. The estimates
of those sections use the bound
$|b_e|\le\beta$ and the invariance of Haar measure on $S^3$, regarded as the group of unit
quaternions, and no correlation inequality. Its output is a decay bound for one-site observables in
the distance to the pinned boundary, which we state as Proposition~\ref{prop:input}: in a square
with arbitrary boundary values and couplings in $[-\beta,\beta]$, the expectation of a spin at
distance $r$ from the boundary is at most $A(\beta)e^{-m(\beta)r}$.

Two elementary steps turn this into the theorems.

\emph{Conditioning on a ring.} Given a site $x$ of a finite pinned system and $r\le\dinf(x,P)$,
condition on all spins outside the open box of radius $r$ around $x$. By the Markov property the
conditional measure inside the box is the measure of a square whose boundary is the ring
$\{z:\ninf{z-x}=r\}$, pinned to whatever values the conditioning gives. The proposition applies to
every such value, so the conditional expectation of $\sigma_x$ has norm at most $A e^{-mr}$, whatever
happens outside. This gives Theorem~\ref{thm:one}; Theorem~\ref{thm:two} follows because
$\sigma_y$ is measurable with respect to the conditioning when $\ninf{x-y}\ge r$; and
Theorem~\ref{thm:gibbs} follows from the same computation with the DLR equations. Free boundary
conditions, pins in arbitrary position and infinite volume are all reduced to the one geometry the
proposition treats.

\emph{Conditioning on $n-4$ coordinates.} For $n\ge5$ write each spin as
$\sigma=(\rho u,\tau)$ with $\tau\in\R^{n-4}$ its last $n-4$ coordinates,
$\rho=\sqrt{1-|\tau|^2}$ and $u\in S^3$. Under $\omega_n$ the direction $u$ is uniform on $S^3$ and
independent of $\tau$, and $\sigma_x\cdot\sigma_y=\rho_x\rho_y\,u_x\cdot u_y+\tau_x\cdot\tau_y$. Given
all the $\tau$'s, the $u$'s therefore form an $O(4)$ model with couplings
$b_{xy}\rho_x\rho_y\in[-\beta,\beta]$ and no external field, and the proposition applies to it. This
is where it matters that the proposition allows arbitrary signs and arbitrary magnitudes below
$\beta$, including zero.

The first step is a standard use of the Markov property. The second is an exact dimensional
reduction; a conditioning of this kind is used in \cite{OAI215} for positive couplings. Neither step
uses the sign of the couplings.

\subsection{What is not proved}

The case $n=3$ with couplings of arbitrary sign is not reached: the proposition is specific to
$S^3$, and conditioning on coordinates only lowers the number of components. For $n=2$ the
statements are false, since the two-dimensional rotator model with positive couplings has
power-law decay at low temperature~\cite{FS}. The theorems concern the spin one- and two-point
functions. They do not give decay of general truncated correlations, such as those of the bond
energies $\sigma_x\cdot\sigma_y$, nor uniqueness of the infinite-volume Gibbs measure. In \cite{OAIO4}, decay of general
correlations and uniqueness of the periodic local limit are derived for positive couplings by an
association argument that is not available for couplings of arbitrary sign. Other lattices, couplings of longer range and external fields are
not treated.

\section{The pinned-square estimate}\label{sec:input}

For an integer $S\ge1$ let $Q_S:=\{0,\dots,S\}^2$, let $\partial Q_S$ be the set of its sites with a
coordinate equal to $0$ or $S$, and let $E(Q_S)$ be its nearest-neighbour edges. For
$b\in\R^{E(Q_S)}$ and $\eta\in(S^3)^{\partial Q_S}$ let $\langle\cdot\rangle^{\eta}_{Q_S,b}$ be the
expectation of the finite pinned system $(Q_S,E(Q_S),\partial Q_S,b,\eta)$ with $n=4$.

\begin{proposition}[Pinned-square estimate; {\cite[Section~3, (3.61)]{OAIO4}}]\label{prop:input}
For every $\beta>0$ there are constants $A(\beta)\ge1$ and $m(\beta)>0$, with $m(\beta)$ of the form
\eqref{eq:rate}, such that for every integer $S\ge1$, every $b\in[-\beta,\beta]^{E(Q_S)}$, every
$\eta\in(S^3)^{\partial Q_S}$, every $x\in Q_S\setminus\partial Q_S$ and every unit vector
$a\in\R^4$,
\begin{equation}\label{eq:input}
\bigl|\langle a\cdot\sigma_x\rangle^{\eta}_{Q_S,b}\bigr|\ \le\
A(\beta)\,\exp\bigl(-m(\beta)\,\dinf(x,\partial Q_S)\bigr).
\end{equation}
\end{proposition}

\begin{remark}[How the statement is read from \cite{OAIO4}]\label{rem:reading}
The estimate (3.61) of \cite{OAIO4} is stated in running text, without a list of hypotheses.
Proposition~\ref{prop:input} is that estimate in the following reading. To avoid a clash with our
notation we write the manuscript's own symbols in sans serif: its scalar parameters
$\mathsf b\le\mathsf B$, its constants $\mathsf C,\mathsf c$, and the support $\mathsf A$ of an
observable. Its square $Q(S)$ is our $Q_S$.

(i) \emph{The class.} Section~3.1 of \cite{OAIO4} works on $Q_S$ with all boundary spins fixed. Spins
are unit quaternions $q_x$, the bond variable is the real part $t_e$ of $q_yU_eq_x^{-1}$ for a fixed
unit quaternion $U_e$ on each edge (the twist), and the density is proportional to
$\exp(\sum_e w_et_e)$ with signed coefficients $|b_e|\le\mathsf b\le\mathsf B$, where $w_e=b_e$ except
on edges tangent to the boundary. For unit quaternions the real part of $q_yq_x^{-1}$ is the Euclidean
inner product $q_x\cdot q_y$ in $\R^4$, so $U_e=1$ gives \eqref{eq:model} with $n=4$; edges tangent to
the boundary join two pinned spins and contribute a constant. We apply the manuscript with
$\mathsf b=\beta$ and $\mathsf B=\max(\beta,B_0)$, where $B_0$ is the fixed threshold above which the
estimates of that section hold.

(ii) \emph{The estimate.} (3.61) bounds $|\E O|$ by
$\mathsf C\|O\|_\infty|\mathsf A|e^{-\mathsf c\,d_{\mathrm{pin}}/s}$ for a bounded observable $O$
supported on $\mathsf A$ whose average under a common left rotation of the spins in $\mathsf A$
vanishes. For $O(q)=a\cdot q_x$ the average over left rotations $k$ is
$\int a\cdot(kq_x)\,dk=\int a\cdot q\,\omega_4(dq)=0$, because $k\mapsto kq_x$ carries Haar measure to
$\omega_4$; here $|\mathsf A|=1$. The manuscript does not define $d_{\mathrm{pin}}$. We read it as the
distance from $x$ to the pinned boundary in the maximum norm, which is the norm the manuscript says
it uses for distances between supports. Its text states that signed couplings and twists are allowed
in this step.

(iii) \emph{Sites near the boundary.} In the terminology of \cite[Sections~3.9--3.10]{OAIO4}, the
argument tests interior coarse vertices and seeds a percolation argument on a boundary layer of fixed
width, which it does not specify; it does not treat coarse vertices whose star of cells meets the
pinned boundary. Taking the boundary layer at least as wide as a star together with its collar covers
them, and the width only enters the constant. For $\dinf(x,\partial Q_S)$ below a fixed multiple of
the scale $s$, the bound \eqref{eq:input} holds trivially once $A(\beta)$ is large, since
$|a\cdot\sigma_x|\le1$. Accordingly $A(\beta)$ is the constant $\mathsf C$ of (3.61), enlarged by a
factor depending only on $\mathsf c$ and on these fixed widths.

(iv) \emph{Constants and scale.} The constants of \cite[Section~3]{OAIO4} are independent of the
lattice size and of the particular couplings and pins. The scale is $s=R_*M_*$ with
$\log R_*\le\pi\mathsf b+C_D\sqrt{\mathsf B\log\mathsf B}$ by (3.54) of \cite{OAIO4} and
$M_*=\lceil\mathsf B^{D+D'}\rceil$ for fixed exponents $D,D'$. Hence $s=s(\beta)\le\Xi(\beta)$ when
the absolute constant $C_0$ in \eqref{eq:Xi} is large enough; small values of $\beta$ are covered
because $\mathsf B\ge B_0$ and $\Xi(\beta)\ge e^{C_0\sqrt{\log2}}$. Then \eqref{eq:input} holds with
$m(\beta)=c(\beta)/s(\beta)$, where $c(\beta)$ is the constant $\mathsf c$ of (3.61) for these values
of $\mathsf b$ and $\mathsf B$. At (3.61) the manuscript does not say whether $\mathsf c$ depends on
$\mathsf B$, which is why \eqref{eq:rate} is written with $c(\beta)$; its Theorem~3.1 and
Corollary~1.2, which rest on the same chain of estimates for positive couplings, are stated with
absolute constants.
\end{remark}

\begin{remark}[Standing of the input]\label{rem:standing}
The manuscript~\cite{OAIO4} is not refereed. Section~3 of it does not depend on its later sections,
and of Section~3 we use only the path to (3.61): the covariance bound and the association argument
stated there for positive couplings are not used. Our theorems are therefore conditional on
Proposition~\ref{prop:input} and on nothing else from \cite{OAIO4}. Proposition~\ref{prop:input} is the
estimate (3.61) in the reading of Remark~\ref{rem:reading}, which the manuscript does not spell out.
\end{remark}

\section{Proofs}\label{sec:proofs}

For $x\in\Z^2$ and an integer $r\ge1$ let $\Lambda_r(x):=\{z\in\Z^2:\ninf{z-x}\le r\}$,
$\Lambda^\circ_r(x):=\{z:\ninf{z-x}<r\}$ and $R_r(x):=\Lambda_r(x)\setminus\Lambda^\circ_r(x)$, the
ring. The box $\Lambda_r(x)$ is a translate of $Q_{2r}$, its ring is the translate of
$\partial Q_{2r}$, and $\dinf(x,R_r(x))=r$. For couplings $b$ on the edges of $\Lambda_r(x)$ and
$\eta\in(\Sph)^{R_r(x)}$ we write $\langle\cdot\rangle^{\eta}_{r,x,b}$ for the expectation of the
finite pinned system on $\Lambda_r(x)$ with all its edges, pinned on the ring to $\eta$. When $x$
and $r$ are fixed we write $R$ for $R_r(x)$, and from now on $A$ and $m$ for $A(\beta)$ and $m(\beta)$.

\begin{lemma}[Conditioning on a ring]\label{lem:ring}
Let $(V,E,P,b,\xi)$ be a finite pinned system, $x\in V\setminus P$, and $r\ge1$ an integer with
$r\le\dinf(x,P)$. Extend $b$ by zero to the edges of $\Lambda_r(x)$ that are not in $E$. Then for
every bounded measurable $g$ on $\Sph$ and every bounded measurable function $F$ of the spins at
sites of $V\setminus\Lambda^\circ_r(x)$ there is a signed measure $\nu_F$ on $(\Sph)^{R_r(x)}$, of total
variation at most $\sup|F|$, such that
\begin{equation}\label{eq:ring}
\langle F\,g(\sigma_x)\rangle=\int\nu_F(d\eta)\,\langle g(\sigma_x)\rangle^{\eta}_{r,x,b}.
\end{equation}
For $F=1$ it is a probability measure.
\end{lemma}

\begin{proof}
Add each site of $\Lambda_r(x)\setminus V$ to the system as a free site with no incident edge of
non-zero coupling; its spin is independent of the rest and uniform, and no expectation of a function
of the original spins changes. Since $r\le\dinf(x,P)$, no site of $\Lambda^\circ_r(x)$ is pinned.
The density \eqref{eq:model} is a product of factors attached to edges, and the edges with an
endpoint in $\Lambda^\circ_r(x)$ have both endpoints in $\Lambda_r(x)$. Hence, conditionally on all
spins outside $\Lambda^\circ_r(x)$, the spins inside have density proportional to
$\exp\bigl(\sum b_{zw}\sigma_z\cdot\sigma_w\bigr)$, the sum being over edges with an endpoint in
$\Lambda^\circ_r(x)$, with respect to $\prod_{z\in\Lambda^\circ_r(x)}\omega_n(d\sigma_z)$. This
conditional law depends on the outside spins only through their values $\eta$ on the ring, and it is
the measure $\langle\cdot\rangle^{\eta}_{r,x,b}$: the edges with both endpoints on the ring join pinned
spins and contribute a constant. Integrating $F$ times the conditional expectation of $g(\sigma_x)$
gives \eqref{eq:ring}, with $\nu_F$ the image on the ring of the measure with density $F$ with
respect to the law of the spins outside $\Lambda^\circ_r(x)$.
\end{proof}

\begin{proposition}[Decay in a pinned box]\label{prop:box}
Assume Proposition~\ref{prop:input}. Let $n\ge4$, $\beta>0$, $x\in\Z^2$ and $r\ge1$. For all
couplings $b$ on the edges of $\Lambda_r(x)$ with values in $[-\beta,\beta]$ and every
$\eta\in(\Sph)^{R_r(x)}$,
\begin{equation}\label{eq:box}
\bigl|\langle\sigma_x\rangle^{\eta}_{r,x,b}\bigr|\ \le\ A(\beta)\,e^{-m(\beta)r}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{The case $n=4$.} After a translation, $\langle\cdot\rangle^{\eta}_{r,x,b}$ is the measure
$\langle\cdot\rangle^{\eta}_{Q_{2r},b}$ of Section~\ref{sec:input}, and $x$ is at distance $r$ from
the boundary. Proposition~\ref{prop:input} gives
$|\langle a\cdot\sigma_x\rangle^{\eta}_{r,x,b}|\le A e^{-mr}$ for every unit vector $a$, and the
supremum over $a$ is \eqref{eq:box}.

\emph{The case $n\ge5$.} Split $\R^n=W\oplus W^\perp$ with $W$ spanned by the first four coordinate
vectors, and write a point of $\Sph$ as $\sigma=(\rho u,\tau)$, where $\tau\in\R^{n-4}$ is the
component in $W^\perp$, $\rho=\sqrt{1-|\tau|^2}\in[0,1]$, and $u\in S^3\subset W$ is the direction of
the component in $W$, defined when $\rho>0$. The set $\{\rho=0\}$ is a sphere of dimension $n-5$ and
has $\omega_n$-measure zero.

\emph{Claim 1: under $\omega_n$, $u$ is uniform on $S^3$ and independent of $\tau$.} The group $O(4)$
acting on $W$ and trivially on $W^\perp$ preserves $\omega_n$, fixes $\tau$ and maps $u$ to $gu$.
For a Borel set $T$ of values of $\tau$, the finite measure $U\mapsto\omega_n(\tau\in T,\ u\in U)$ on
$S^3$ is therefore $O(4)$-invariant, so it equals $\omega_n(\tau\in T)\,\omega_4(U)$ by uniqueness of
the invariant probability measure on $S^3$.

\emph{Claim 2: the conditional law of the directions.} For two points,
$\sigma_z\cdot\sigma_w=\rho_z\rho_w\,u_z\cdot u_w+\tau_z\cdot\tau_w$. Write the ring values as
$\eta_p=(\rho_pu_p,\tau_p)$, choosing $u_p$ arbitrarily when $\rho_p=0$; the choice is immaterial,
because every coupling $b'$ defined below vanishes at such a site. By Claim~1 the measure
$\langle\cdot\rangle^{\eta}_{r,x,b}$ has density proportional to
\[
\exp\Bigl(\sum_{\{z,w\}}b_{zw}\rho_z\rho_w\,u_z\cdot u_w\Bigr)\,
\exp\Bigl(\sum_{\{z,w\}}b_{zw}\,\tau_z\cdot\tau_w\Bigr)
\]
with respect to the product over $z\in\Lambda^\circ_r(x)$ of $\omega_4(du_z)$ and the law of
$\tau_z$ under $\omega_n$, the sums being over the edges $\{z,w\}$ of $\Lambda_r(x)$ with an endpoint in
$\Lambda^\circ_r(x)$. The second factor does not involve the directions. Conditionally on
$(\tau_z)_{z\in\Lambda^\circ_r(x)}$, the directions $(u_z)_{z\in\Lambda^\circ_r(x)}$ therefore have
the law $\langle\cdot\rangle^{u|_{R}}_{r,x,b'}$ of the system with $n=4$, with couplings
$b'_{zw}:=b_{zw}\rho_z\rho_w$ and ring values $(u_p)$. Since $0\le\rho\le1$ we have
$|b'_{zw}|\le\beta$, and no external field has appeared.

\emph{Conclusion.} For $i\le4$, $\sigma^i_x=\rho_xu^i_x$ and $\rho_x$ is a function of $\tau_x$, so by
Claim~2 and the case $n=4$ applied to the couplings $b'$,
\[
\bigl|\langle\sigma^i_x\rangle^{\eta}_{r,x,b}\bigr|
=\bigl|\bigl\langle\rho_x\,\langle u^i_x\rangle^{u|_R}_{r,x,b'}\bigr\rangle^{\eta}_{r,x,b}\bigr|
\le A e^{-mr}.
\]
For a general unit vector $a\in\R^n$ choose $g\in O(n)$ with $g^Te_1=a$. The image of
$\langle\cdot\rangle^{\eta}_{r,x,b}$ under $\sigma\mapsto g\sigma$ applied to every spin is
$\langle\cdot\rangle^{g\eta}_{r,x,b}$, so
$\langle a\cdot\sigma_x\rangle^{\eta}_{r,x,b}=\langle\sigma^1_x\rangle^{g\eta}_{r,x,b}$, which is
bounded by $Ae^{-mr}$ by what precedes, the bound being uniform in the ring values. Taking the
supremum over $a$ gives \eqref{eq:box}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
If $P=\emptyset$, the free measure is invariant under $\sigma\mapsto-\sigma$ applied to all spins, so
$\langle\sigma_x\rangle=0$. Otherwise let $r:=\dinf(x,P)\ge1$ and apply Lemma~\ref{lem:ring} with
$F=1$ and $g(\sigma)=a\cdot\sigma$ for a unit vector $a$. By \eqref{eq:ring} and
Proposition~\ref{prop:box}, $|\langle a\cdot\sigma_x\rangle|\le Ae^{-mr}$, and the supremum over $a$
gives \eqref{eq:one}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
If $x=y$ the bound holds because $A\ge1$. Otherwise let
\[
r:=\min\{\ninf{x-y},\ \dinf(x,P)\}\ \ge1 .
\]
Then $y\notin\Lambda^\circ_r(x)$,
so for unit vectors $a,c\in\R^n$ Lemma~\ref{lem:ring} applies with $F=c\cdot\sigma_y$ and
$g(\sigma)=a\cdot\sigma$:
\[
a^T\langle\sigma_x\sigma_y^T\rangle c=\langle(c\cdot\sigma_y)(a\cdot\sigma_x)\rangle
=\int\nu_F(d\eta)\,\langle a\cdot\sigma_x\rangle^{\eta}_{r,x,b},
\]
which is at most $Ae^{-mr}$ in absolute value by Proposition~\ref{prop:box}, since $|F|\le1$. The
supremum over $a$ and $c$ bounds the operator norm. Exchanging the roles of $x$ and $y$ gives the
same bound with $\dinf(y,P)$ in place of $\dinf(x,P)$, and the better of the two is \eqref{eq:two}.
For the free measure, $\langle\sigma_x\sigma_y^T\rangle$ commutes with every element of $O(n)$ by
invariance, so it is a multiple of the identity, and taking the trace identifies the multiple as
$n^{-1}\langle\sigma_x\cdot\sigma_y\rangle$; then \eqref{eq:free} follows from \eqref{eq:two} with
$P=\emptyset$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gibbs}]
Let $\mu$ be a Gibbs measure for the couplings $b$. For $x\in\Z^2$ and $r\ge1$, the DLR equation for
the finite set $\Lambda^\circ_r(x)$ states that, conditionally on the spins outside
$\Lambda^\circ_r(x)$, the spins inside have the law $\langle\cdot\rangle^{\eta}_{r,x,b}$ with $\eta$
the configuration on the ring; this is the computation in the proof of Lemma~\ref{lem:ring}, and we
refer to \cite{FriedliVelenik} for Gibbs measures and specifications. Hence
$|\mu(a\cdot\sigma_x)|\le Ae^{-mr}$ for every $r\ge1$ by Proposition~\ref{prop:box}, so
$\mu(\sigma_x)=0$. For $x=y$ the two-point bound holds because $\mu(\sigma_x\sigma_x^T)$ is positive semidefinite with
trace $1$ and $A\ge1$. For $x\ne y$ take $r=\ninf{x-y}$; then $\sigma_y$ is a function of the spins
outside $\Lambda^\circ_r(x)$, and for unit vectors $a,c\in\R^n$
\[
\bigl|a^T\mu(\sigma_x\sigma_y^T)c\bigr|
=\bigl|\mu\bigl((c\cdot\sigma_y)\,\langle a\cdot\sigma_x\rangle^{\sigma|_{R}}_{r,x,b}\bigr)\bigr|\le Ae^{-mr}.
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sg}]
The bound \eqref{eq:free} holds for every realization with $|b_e|\le\beta$ on all edges. Squaring and
summing over $y$ for fixed $x$ gives \eqref{eq:chi}; the series converges because the number of
$z\in\Z^2$ with $\ninf z=k$ is $8k$ for $k\ge1$. For the overlap, independence of the two samples
gives
\[
\langle q^2\rangle=\frac1{|V|^2}\sum_{x,y\in V}\sum_{i,j=1}^n\langle\sigma^i_x\sigma^j_y\rangle^2
=\frac1{|V|^2}\sum_{x,y\in V}\frac1n\langle\sigma_x\cdot\sigma_y\rangle^2,
\]
using $\langle\sigma_x\sigma_y^T\rangle=n^{-1}\langle\sigma_x\cdot\sigma_y\rangle I$, and
\eqref{eq:free} bounds the right side as in \eqref{eq:overlap}.
\end{proof}

\begin{remark}[Where $n\ge4$ and dimension two enter]\label{rem:where}
Lemma~\ref{lem:ring} and the deductions of the theorems from Proposition~\ref{prop:box} hold for every
$n$ and in every dimension. The
reduction in Proposition~\ref{prop:box} lowers the number of components, so it can only transfer a
bound from $n=4$ upwards. The restrictions to $n\ge4$ and to $\Z^2$ therefore come from
Proposition~\ref{prop:input} alone.
\end{remark}

\end{document}